\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Fourteen directions for graphs of girth at least five},
 pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory},
 pdfkeywords={girth five, Zarankiewicz numbers, Erdos problem 573, finite fields}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\allowdisplaybreaks[1]
\title{\bfseries Fourteen directions for graphs of girth at least five}
\author{Bernardo Quintero\\[-1pt]
\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{December 2026}
\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
We construct arbitrarily large $n$-vertex graphs without triangles or
four-cycles having more than $1.001171(n/2)^{3/2}$ edges. The construction
uses the affine matchings of Howe, Huffman, Kohlmeyer and Kruer. We
partition the nonzero labels by the fourteen directions of the affine
plane over $\F_{13}$. The gain over Nagy's bound concerns the limit superior.
His smaller asymptotic factor holds for all sufficiently large orders
up to a vanishing error. We also determine the largest constant obtainable when the
labels are partitioned by the one-dimensional subspaces over a prime
field as specified here.
\end{abstract}

\section{The edge ratio}

How much does a graph gain by allowing odd cycles of length at least
five? Write $f(n)=\ex(n,\{C_3,C_4\})$ and let $z(n,C_4)$ be the
maximum number of edges in a bipartite $C_4$-free graph on $n$ vertices.
The latter is asymptotic to $(n/2)^{3/2}$ by the standard
pair count, the incidence graphs of projective planes and the
density of primes \cite[Section~1]{N}. Erd\H{o}s conjectured that
$f(n)$ has the same leading term. See the discussion in
Erd\H{o}s and Simonovits \cite[pp.~277--278]{ES} and Problem~573 in
Bloom's collection \cite{B}.

Howe, Huffman, Kohlmeyer and Kruer \cite[Theorem~1.1]{HHKK}
disproved the conjecture. On an infinite sequence of orders their
graphs have edge ratio $e/(n/2)^{3/2}$ tending to $1.0000452\ldots$.
Allen, Keevash, Sudakov and Verstra\"ete
\cite[Conjecture~1.7]{AKSV} predicted a gap even for the limit
inferior. Nagy \cite[Theorem~1.3]{N} proved their conjecture by showing
\[
 \liminf_{n\to\infty}\frac{f(n)}{z(n,C_4)}
 \ \ge\ \frac{164}{175}\left(\frac{70}{67}\right)^{3/2}
 =1.00078469\ldots .
\]
We change the labels in the construction of Howe and his coauthors.

\begin{theorem}\label{thm:main}
For every positive integer $m$, put $q=169^m$. There is a graph of
girth at least five with
\[
 n=\frac{329}{169}q^2\qquad\text{and}\qquad
 e=\frac{27460}{169^2}q^3.
\]
Consequently
\begin{equation}\label{eq:rho}
 \limsup_{n\to\infty}\frac{f(n)}{z(n,C_4)}
 \ \ge\ \rho:=\sqrt{\frac{6032412800}{6018307841}}
 =1.00117115\ldots .
\end{equation}
\end{theorem}

Every graph in the theorem has edge ratio exactly $\rho$.
The first one has $55\,601$ vertices and $4\,640\,740$ edges.
The constant $\rho$ exceeds both $1.001171$ and the lower bound
on the limit superior implied by Nagy's theorem. Successive orders
differ by a factor of $169^2$, so the subsequence bound
does not improve Nagy's guarantee for all orders.

The construction starts with two families of columns. We delete some
columns from the first family and add matchings within the second.
The difficulty is to use the same deletions to protect many different
matchings from short cycles. Howe and his coauthors do this by
partitioning a multiplicative group into dilates of a short interval
and its negative. In their example $\{1,\ldots,7\}$ represents the
seven cosets of the subgroup of seventh powers in $\F_{659}^\times$.

Instead we use a plane as the label space. On every line through the
origin we have a copy of the same prime field, so a half-interval and
its negative automatically cover that line away from zero. The lines
can be used independently. Only an addition problem on one line
remains.

Section~\ref{sec:graph} gives the construction and the proof
of Theorem~\ref{thm:main}. Section~\ref{sec:opt} allows arbitrary sets
on each line and uses Pollard's theorem twice to show why the choice
of thirteen is optimal in this family.

\section{The construction}\label{sec:graph}

We use a column to mean a copy of $\F_q$ with a fixed first coordinate.
There are two kinds of columns, called roots and leaves as in
\cite{HHKK}. Columns of different kinds are disjoint even when they
have the same first coordinate.

\subsection{Labels on lines}

Write $K=\F_{169}\subseteq F=\F_q$. Choose a surjective $K$-linear
map $T:F\to K$, for example the first coordinate in a basis. Each
label has $q/169$ preimages. In the prime field inside $K$ take
\[
 I=\{1,\ldots,6\},\qquad D=\{1,\ldots,9\}.
\]
Choose one nonzero vector $\mu$ from each of the fourteen
one-dimensional $\F_{13}$-subspaces of $K$. The sets $\mu I$ and
$-\mu I$ over these fourteen choices partition $K^\times$, since
$I$ and $-I$ partition $\F_{13}^\times$.

Use all leaf columns $x\in F$ and the root columns
\[
 R=\{a\in F:T(a^{-1})\notin D\}.
\]
Here and below $0^{-1}=0$ by convention, so $0\in R$.
For each $\mu$, define two sets of leaf columns
\[
 B_\mu=\{(\mu v)^{-1}:T(v)\in I\},\qquad
 C_\mu=\{-(\mu w)^{-1}:T(w)\in I\}.
\]
The reciprocal labels $T(x^{-1})$ of these sets lie in $\mu I$ and
$-\mu I$, respectively, by linearity. Each leaf column with nonzero
reciprocal label occurs exactly once. The remaining columns,
including $x=0$, will meet only roots.

\subsection{The matchings}

Join a root $(a,s)$ and a leaf $(x,t)$ whenever
\begin{equation}\label{eq:root}
 t-s=ax.
\end{equation}
For $x=(\mu v)^{-1}\in B_\mu$ and $y=-(\mu w)^{-1}\in C_\mu$,
join the leaves $(x,t)$ and $(y,u)$ whenever
\begin{equation}\label{eq:leaf}
 u-t=\mu xy\qquad\text{and}\qquad T(v+w)\in D.
\end{equation}
These are all the edges. For fixed columns the difference equation
specifies a perfect matching. The equations are those of
\cite[Section~3]{HHKK}, whose Section~7 identifies the underlying
three-part construction of Lv, Lu and Fang
\cite[proof of Theorem~2]{LLF}.

There are two reasons for using $D$. Its first six elements exclude
the common neighbours that could produce four-cycles. The extra
three allow more leaf matchings without producing triangles. For
instance, the label pair $(3,6)$ gives a matching, whereas $(4,6)$ does
not.

\begin{lemma}\label{lem:short}
The graph contains neither a triangle nor a four-cycle.
\end{lemma}

\begin{proof}
A triangle must have one root and one edge of
\eqref{eq:leaf}, since the roots are independent and the leaves
span a bipartite graph. Subtracting the two root equations gives
$a(y-x)=\mu xy$. Both $x$ and $y$ are nonzero. Division by $\mu xy$
now gives $a(v+w)=1$, contrary to $T(v+w)\in D$ and $a\in R$.

For a four-cycle, group together the roots, make each $B_\mu$ and
each $C_\mu$ a separate group of columns, and put the unused leaf
columns in one last group. All groups are independent. The graph on these groups is contained in
a star with a matching among its leaves. A four-cycle visiting four
distinct groups would project to a four-cycle in this graph. Such a
cycle would contain a two-edge path among the leaves, which a matching
cannot contain. Thus a group repeats, and since consecutive groups
differ, two opposite vertices lie in the same group.

Two distinct roots $(a,s),(a',s')$ with a common leaf satisfy
$(a-a')x=s'-s$. Thus $a\ne a'$ and both coordinates of the leaf are
determined. The same calculation gives at most one common root to any
two distinct leaves. This settles the unused group.

Suppose now that $(x,t),(x',t')$ belong to the same $B_\mu$.
Common neighbours among the roots and among the leaves would give,
respectively,
\[
 t-t'=a(x-x'),\qquad t-t'=-\mu y(x-x').
\]
If $x=x'$ neither is possible. Otherwise each equation determines
at most one column, and the matching determines the vertex in it.
Having both kinds of neighbour would force
$a=-\mu y=w^{-1}$, whose reciprocal label belongs to $I\subseteq D$.
For two leaves in $C_\mu$ the corresponding slopes are $a$ and
$\mu x=v^{-1}$, with the same contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
There are $160q/169$ root columns and $q$ leaf columns.
They account for $329q^2/169$ vertices and $160q^3/169$ edges
between roots and leaves. Of the $36$ ordered pairs in $I^2$, exactly
six have sum greater than nine, with no wraparound modulo thirteen.
Each of the other thirty gives $(q/169)^2$ pairs of columns and hence
$q(q/169)^2$ edges in a given direction. In all,
\[
 e=\frac{160}{169}q^3+14\cdot30\,\frac{q^3}{169^2}
   =\frac{27460}{169^2}q^3 .
\]
Lemma~\ref{lem:short} proves the girth assertion. Substitution gives
$8e^2/n^3=\rho^2$, and letting $m$ tend to infinity
gives~\eqref{eq:rho}.
\end{proof}

\section{How much can the directions gain?}\label{sec:opt}

Let $p$ be an odd prime, $Q=p^r$ with $r\ge2$, and $q=Q^m$ with
$m\ge1$. Use $K=\F_Q$, $F=\F_q$ and a surjective $K$-linear
map $T:F\to K$. This time take any $D\subseteq\F_p^\times$ of size
$d$. As before, retain exactly the roots whose reciprocal labels lie
outside $D$ and use all leaf columns.

For each one-dimensional $\F_p$-subspace of $K$ choose a nonzero
representative $\mu$. Allow two label sets $A,B$, possibly equal,
on that direction, subject to
\begin{equation}\label{eq:scope}
 A,B\subseteq D,\qquad A\cap(-B)=\varnothing .
\end{equation}
Use $T(v)\in A$ in $B_\mu$ and $T(w)\in B$ in $C_\mu$, with the same
rules \eqref{eq:root} and \eqref{eq:leaf}. Here $A,B$ are sets of labels and $B_\mu,C_\mu$
are sets of columns. The label sets may vary with $\mu$. Condition~\eqref{eq:scope} keeps the two sides disjoint,
and Lemma~\ref{lem:short} applies verbatim.

\begin{theorem}\label{thm:best}
In this family the largest edge ratio is $\rho$.
Attaining it requires $p=13$, $r=2$ and $d=9$.
\end{theorem}

The theorem concerns a common deletion set in the prime field.
It leaves open constructions with more general deletion sets or
different matchings.

For sets $A,B,D$ on one direction, put
\[
 E=|\{(a,b)\in A\times B:a+b\in D\}|.
\]
Let $\overline E$ be the average of $E$ over the $(Q-1)/(p-1)$
directions. Inversion, extended by $0^{-1}=0$, permutes $F$, and
$0\in R$. Thus $|R|=q-dq/Q$ and $n=(2-d/Q)q^2$. In a direction
with count $E_\mu$, there are $E_\mu(q/Q)^2$ pairs of columns,
each with a perfect matching of $q$ edges. Including the root edges
gives
\[
 e=(1-d/Q)q^3+q(q/Q)^2\sum_\mu E_\mu.
\]
Dividing by $(n/2)^{3/2}$ gives
\begin{equation}\label{eq:average}
 R(p,Q,d,\overline E)
 =\frac{1-d/Q+\dfrac{Q-1}{p-1}\,\overline E/Q^2}
        {(1-d/(2Q))^{3/2}}.
\end{equation}
Since this increases with $\overline E$, it suffices to bound the
best single direction. We need to take account of the disjointness
condition as well as the number of possible sums.

\subsection{Two counts of the missing sums}

We may enlarge $A$ and $B$ until $A\cup(-B)=D\cup(-D)$. Indeed, an
unused element of $D$ outside $A\cup(-B)$ can be added to $A$, and
an unused element of $-D$ can be added to $-B$. Neither operation
decreases $E$. Interchange $A,B$ if necessary so that $a=|A|\le b=|B|$.

Write $H=\F_p^\times\setminus D$ and $W=H\cap(-H)$. Put
\[
 h=|H|=p-1-d,\qquad |W|=2j,\qquad
 2l=p-1-2j=a+b.
\]
The size of $W$ is even since it is a union of opposite pairs.
In particular $l\le b\le d$ and $ab\le l^2$. Since $D\subseteq
A\cup(-B)$, we also have $d\le 2l$. For nonnegative
integers $u$, define
\[
 G_l(u)=t(2u+1-t),\qquad t=\min(l,u).
\]

The factors of $G_l(u)$ have opposite parity, so $G_l(u)$ is even.

\begin{lemma}\label{lem:cap}
Suppose that $A,B$ satisfy \eqref{eq:scope}, $A\cup(-B)=D\cup(-D)$
and $a=|A|\le |B|=b$.
The loss $ab-E$ is at least each of
\begin{align}
 L_1&=\left\lfloor\frac{(2l-d)^2}{4}\right\rfloor,\label{eq:first}\\
 L_2&=\frac{G_l(h-j)+G_l(j)}2-2jh.\label{eq:second}
\end{align}
If $d\le l+1$, then also $E\le\binom d2$.
\end{lemma}

\begin{proof}
For subsets $U,V$ of $\F_p$, let $r_{U,V}(x)$ count ordered
representations of $x$ as $u+v$. Pollard's theorem \cite{P} gives
\begin{equation}\label{eq:pollard}
 \sum_{x\in\F_p}\min(t,r_{U,V}(x))
 \ge t\min(p,|U|+|V|-t)
\end{equation}
for integers $1\le t\le\min(|U|,|V|)$. At $t=0$ both sides vanish.
Apply this with $U=A,V=B$.
At most $dt$ of the sum comes from $D$. The other terms contribute
at most $ab-E$, so $ab-E\ge t(2l-d-t)$. Taking
$t=\lfloor(2l-d)/2\rfloor$ proves~\eqref{eq:first}.
This choice is allowed because $2l-d\le a$.

The first bound only uses the sizes. To use the signs, count the
elements of $B$ which leave $B$ under translation. Put
\[
 g(x)=|\{y\in B:y-x\notin B\}|.
\]
Then $g(0)=0$ and $g(x)=g(-x)$, since the overlap of $B$ with its
translate is the same in either direction. For $x\in H$, a point
$y$ counted by $g(x)$ cannot have $y-x=0$, since $x\notin B$.
As $B\cup(-A)=\F_p^\times\setminus W$, either $y-x\in -A$,
giving a representation $x=(x-y)+y$, or $y-x\in W$. Hence
\[
 ab-E=\sum_{x\in H}r_{A,B}(x)
 \ \ge\ \sum_{x\in H}g(x)-2jh.
\]
Here $0$ has no representation by~\eqref{eq:scope}.

To bound the last sum from below, take any set $S\subseteq\F_p^\times$
of size $2u$ with $u\le h$. Apply~\eqref{eq:pollard} to
$B$ and $-(\F_p\setminus B)$, whose representation function is $g$.
The threshold $t=\min(l,u)$ is at most $b$ and at most
$h\le p-b$. Outside $S$, zero contributes nothing and the other
$p-1-2u$ terms contribute at most $t$ each. Thus
\[
 \sum_{x\in S}g(x)\ge t(p-t)-t(p-1-2u)=G_l(u).
\]
By symmetry, twice the sum over $H$ equals the sum over
$H\cup(-H)$ plus the sum over $W$. These sets have sizes $2(h-j)$
and $2j$, proving~\eqref{eq:second}.

Finally, $A\cap(-A)$ lies in $D\setminus B$ and has even size.
When $d\le l+1$ this forces $A\cap(-A)=\varnothing$. Each eligible
sum $x+y=z$, with $x\in A$ and $y\in B$, gives a pair of distinct
elements $y,z$ of $D$. Its direction is determined, since at most
one of $z-y$ and $y-z$ belongs to $A$. There are at most $\binom d2$
such pairs.
\end{proof}

For the fourteen-direction example the distinction matters.
We have $l=6$, $h=3$ and $j=0$. The first bound allows $34$
pairs. The second forces a loss of six, exactly the six excluded in
the construction.

\subsection{The maximum}

\begin{proof}[Proof of Theorem~\ref{thm:best}]
First we bound the range in which an improvement could occur.
Write $k=p-1$. By~\eqref{eq:first},
\[
 4E\le d(2k-d)+1.
\]
Indeed, $4E\le4l^2-(2l-d)^2+1=d(4l-d)+1$ and $2l\le k$.
The enlargement preserves $d$ and can only increase $E$, so the
bound holds before enlargement as well. Since
$(1-d/(2Q))^{3/2}\ge1-3d/(4Q)$, equation~\eqref{eq:average} gives
\[
 R(p,Q,d,E)-1
 \le \frac{E/k-d/4}{Q-3d/4}
 \le \frac{k/16+1/(4k)}{Q-3k/4}.
\]
The last step uses $d(k-d)\le k^2/4$. If $Q\ge80p$, the last
fraction is at most $1/954$. For $p=3$ substitute $k=2$ and
$Q\ge240$. For $p\ge5$ the numerator is at most $5k/64$, while
the denominator exceeds $(80-3/4)k$. In particular $R<\rho$.

It remains to check $p^{r-1}<80$. The full range of the finite
comparison is
\[
 \begin{gathered}
  p=3,5,\ldots,79\text{ prime},\quad r\ge2,\quad p^{r-1}<80,\\
  0\le d\le p-1,\quad
  \max(0,(p-1)/2-d)\le j\le \lfloor(p-1-d)/2\rfloor .
 \end{gathered}
\]
The bounds on $j$ express $l\le d$ and $2j\le h$.
For each tuple use $C=l^2-\max(L_1,L_2)$, decreased to
$\min(C,\binom d2)$ when $d\le l+1$. By the enlargement above,
$E\le C$ for every admissible pair. The comparison is
\begin{equation}\label{eq:test}
 \frac{8\big((p-1)Q(Q-d)+(Q-1)C\big)^2}
      {(p-1)^2 Q(2Q-d)^3}
 \ \le\ \frac{6032412800}{6018307841}.
\end{equation}
The left side is $R(p,Q,d,C)^2$. Cross multiplication for all
$5\,621$ tuples gives equality only at $(p,r,d,j)=(13,2,9,0)$,
where $C=30$. The calculation appears below.
Theorem~\ref{thm:main} attains this value.
\end{proof}

\noindent\begin{minipage}{\linewidth}
\textbf{Reproducing the comparison.}
This Python code uses integer arithmetic.
\begingroup\footnotesize
\begin{verbatim}
count, ties = 0, []
for p in range(3, 80, 2):
    if any(p % i == 0 for i in range(2, p)):
        continue
    r = 2
    while p**(r-1) < 80:
        Q = p**r
        for d in range(p):
            h = p-1-d
            for j in range(max(0, p//2-d), h//2+1):
                l = p//2-j
                def G(u):
                    t = min(l, u)
                    return t*(2*u+1-t)
                U = (2*l-d)**2 // 4
                V = (G(h-j)+G(j))//2 - 2*j*h
                C = l*l - max(U, V)
                if d <= l+1:
                    C = min(C, d*(d-1)//2)
                a = 8*((p-1)*Q*(Q-d)+(Q-1)*C)**2
                b = (p-1)**2 * Q * (2*Q-d)**3
                gap = 6032412800*b - 6018307841*a
                if gap < 0 or C < 0:
                    raise ValueError((p,r,d,j))
                if gap == 0:
                    ties.append((p,r,d,j,C))
                count += 1
        r += 1
print(count, ties)       # 5621 [(13, 2, 9, 0, 30)]
\end{verbatim}
\endgroup
\end{minipage}

\paragraph{Formal verification.}
The accompanying Lean~4 development constructs the graphs in
Theorem~\ref{thm:main}, excludes triangles and proves that two
distinct vertices have at most one common neighbour. It also proves
the following finite version of~\eqref{eq:rho}. Given positive
integers $N,t$, there is such a graph of order $n>N$ with
\[
             e\ \ge\ \rho\,\frac{t}{t+1}\,z(n,C_4).
\]
Indeed, the pair count gives $8b^2\le n^3+8nb$ for the number $b$ of
edges of any bipartite $C_4$-free graph of order $n$. Thus
$b\le (n/2)^{3/2}+n$, and $n\ge8t^2$ suffices. The declaration
\texttt{GirFive.comparison} proves the squared inequality directly.
For Theorem~\ref{thm:best}, \texttt{GirFive.all\_directions} bounds
the squared ratio from~\eqref{eq:average} under the label hypotheses,
including the necessary conditions for equality. Its proof includes
Pollard's inequality and the finite comparison. The general reduction
from matchings to~\eqref{eq:average} is given in the text.

\paragraph{Use of AI.}
AI assisted with the construction, proofs, mathematical exposition,
formalization and verification.

\end{document}